\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=26mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\definecolor{sea}{HTML}{006766}
\definecolor{ink}{HTML}{162E43}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Tuomas Peronvuo},pdftitle={A sharp lower bound in probability for the cover time of every graph}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\1}{\mathbf 1}

\newcommand{\Var}{\operatorname{Var}}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\bfseries PROBABILITY AND MARKOV CHAINS \hfill 26 DECEMBER 2026}
\par\vspace{7mm}
\newcommand{\HH}{\mathcal H}
\newcommand{\sig}{\mathcal S}
\noindent{\LARGE\bfseries\color{ink} A sharp lower bound in probability\\[2pt]
for the cover time of every graph\par}
\vspace{2.5mm}
\noindent{\large\color{sea} A proof by counting visits to disjoint sets\par}
\vspace{2mm}
\noindent{\sffamily\normalsize\color{ink}\textbf{Tuomas Peronvuo}\quad{\color{sea}Independent Researcher}\par}
\vspace{2.5mm}
\noindent\textbf{Abstract.}
For simple random walk on any connected simple graph on $n$ vertices,
from any starting vertex, the probability of covering the graph by
$(1-\epsilon)n\log n$ steps is at most
$45/(\epsilon(\log n)^{1/3})$. The same bound holds for every finite
irreducible reversible chain started in stationarity, with arbitrary
holding and arbitrary stationary probabilities. The leading constant
one is sharp. The proof uses the expected occupation up to the proposed
deadline to partition the state space. Within each part a trace walk
has a controlled commute diameter. A second partition then makes the
total fluctuation small while preserving the leading coupon collection
cost. Independence between these walks is unnecessary. As a consequence,
a stationary mean cover asymptotic to $n\log n$ forces concentration
from every start and makes the largest hitting mean $o(n\log n)$.

\section{Statement}
Let $X_0,X_1,\ldots$ be an irreducible reversible Markov chain on a
set $V$ of size $n\ge3$, with transition matrix $P$ and stationary
law $\pi$. The initial law is $\lambda$. Set
\[
  T_i=\min\{k\ge0:X_k=i\},\quad C=\max_i T_i,\quad
  L=\log n,\quad \pi_{\min}=\min_i\pi_i.
\]
Only $\log_2$ denotes a base-two logarithm. All times are in steps
and a visit at time zero counts.

\begin{thm}\label{main}
For every $0<\epsilon<1$,
\begin{equation}\label{eq:graph}
  \boxed{\quad\PP_\lambda(C\le(1-\epsilon)n\log n)
      \le \frac{45}{\epsilon(\log n)^{1/3}} .\quad}
\end{equation}
This holds in either of the following settings.
\begin{enumerate}
\item The chain is simple random walk on a connected simple undirected
graph and $\lambda$ is arbitrary.
\item The chain is any finite irreducible reversible chain and
$\lambda=\pi$.
\end{enumerate}
For arbitrary $\lambda$ and arbitrary reversible chains one has
\begin{equation}\label{eq:general}
 \PP_\lambda\big(C\le n[(1-\epsilon)L-\log(1+\log(1/\pi_{\min}))]\big)
            \le\frac{45}{\epsilon L^{1/3}} .
\end{equation}
\end{thm}

Thus for every sequence of connected simple graphs, uniformly over
starting vertices, $C\ge(1-o(1))n\log n$ with probability tending to
one. The choice $\epsilon=L^{-1/6}$ suffices. The last assertion gives
the same leading constant from all starts whenever
$\log(1/\pi_{\min})=n^{o(1)}$. The bound on the probability is useful
asymptotically. The numerical constant and the power $1/3$ are not
claimed to be optimal.

\subsection{Context and sharpness}
Feige \cite{Feige} proved the sharp leading lower bound for the
expectation on simple graphs. The question of the corresponding
statement in probability, for every graph and every starting point,
was posed explicitly in 2015 \cite{MO}. Theorem~\ref{main} gives an
affirmative answer. Concentration when the largest hitting mean is
small relative to the cover mean is classical \cite{AF}. Here the
original chain need not have this property. Dubroff and Kahn \cite{DK}
prove an exponentially small upper bound for covering in a fixed
multiple of $n$ steps. Our estimate addresses the larger time scale
close to $n\log n$. For weighted chains see also the expectation
bounds of Goel \cite{Goel}. The exact finite stationary expectation
conjecture of Aldous and Fill \cite[Open Problem 6.30]{AF} is a
separate question.

On the complete graph, after $k$ discoveries the chance of a new one
at each step is $(n-k)/(n-1)$ until the next discovery. The waiting
times are independent geometric variables. The mean is
$(n-1)\sum_{j=1}^{n-1}1/j$ and the variance is at most
$(n-1)^2\sum_{j\ge1}j^{-2}$. This proves sharpness of the leading
constant. Some qualification in \eqref{eq:general} is necessary.
On a path with interior probabilities $3/4$ to go right and $1/4$
to go left, reflect deterministically at each end. This is a reversible
birth and death chain. From the left endpoint the drift before reaching
the right is at least $1/2$, so the mean cover is at most $2(n-1)$
by stopping the drift inequality at the truncated hitting time.
Its smallest stationary probability is exponentially small.

\section{Two estimates for a single chain}\label{sec:local}
Use a generic finite reversible chain on $s$ points, with stationary
law $\nu$, hitting means $h_{ij}=\E_i T_j$, commute distances
$r_{ij}=h_{ij}+h_{ji}$, and diameter $d=\max_{i,j}r_{ij}$.
Set $b_i=\sum_x\nu_x h_{xi}$. The triangle inequality follows by
stopping at an intermediate state. We will use
\begin{equation}\label{basic}
       2 h_{ij}=r_{ij}+b_j-b_i,\qquad
       r_{ij}\ge\frac{4}{\nu_i+\nu_j+2\nu_i P_{ij}}\quad(i\ne j).
\end{equation}
Here and below the notation $P$ also denotes a generic transition
matrix when the chain under consideration is specified.

For a short derivation, let $Q=\operatorname{diag}(\nu)(I-P)$
and let $A$ be its inverse on the orthogonal complement of constants,
extended by zero. The first-step equations give
$Q h_{\cdot j}=\nu-e_j$, treating $\nu$ as a column. Thus
$h_{ij}=(e_i-e_j)^T A(\nu-e_j)$, so
$r_{ij}=(e_i-e_j)^T A(e_i-e_j)$ and
$b_j=(\nu-e_j)^T A(\nu-e_j)$. Expansion gives the first identity
in \eqref{basic}. For the second, apply Cauchy--Schwarz in the
$Q$ energy to $v=e_i-e_j$ to get $4\le r_{ij}v^T Qv$.
Dropping the nonpositive holding corrections in $v^T Qv$ gives the
bound.

\subsection{A lower bound with a diameter error}
For $s\ge2$ write $l=\log s$ and define
\[
  w(s)=\frac{s}{(1+1/l)^2}
       \left[\log\frac{s}{(1+l)(1+2l)}-1\right]_+,\qquad w(1)=0 .
\]
Here $[x]_+=\max(x,0)$. For all $s\ge1$,
\begin{equation}\label{w}
  s\big(\log s-3-\log(1+\log s)-\log(1+2\log s)\big)
      \le w(s)\le s\log s ,
\end{equation}
using $l/(1+1/l)^2\ge l-2$.

\begin{lem}\label{mean}
For any starting state $x$ one has $\E_x C\ge w(s)-d/2$.
\end{lem}
\begin{proof}
Assume $s\ge2$. At least $s/(1+l)$ states have
$\nu_i\le (1+1/l)/s$. Among them draw an undirected edge whenever
either transition between a pair is greater than $1/l$. Each induced
subgraph has average degree at most $2l$ by counting outgoing large
transitions. Greedily choose a vertex of degree at most $2l$ and
delete it together with its neighbors, repeating until exhausted.
The chosen independent set $U$ has size
$k\ge s/((1+l)(1+2l))$. On $U$ the second bound of \eqref{basic}
gives $r_{ij}/2\ge s/(1+1/l)^2$ for distinct $i,j$.

Use the random permutation device of Matthews \cite{Matthews}.
Take a uniform ordering of $U$, independent of the walk. Let $B_j$
be the time all the first $j$ targets have been hit and $Z_j=X_{B_j}$.
For $j\ge2$ the probability of $B_j>B_{j-1}$ is $1/j$, since among
the first $j$ targets the last one in the list has probability $1/j$
to be the last one discovered. At time $B_{j-1}$ with the list
revealed this event is already known. On the event the walk must
hit the new target from $Z_{j-1}$, and $Z_j$ will be that target.
Off the event $Z_j=Z_{j-1}$. By \eqref{basic} and the strong Markov
property,
\[
 \E(B_j-B_{j-1})\ge
    \frac{s}{(1+1/l)^2 j}+\tfrac12\E(b_{Z_j}-b_{Z_{j-1}}).
\]
The potential terms telescope with total at least $-d/2$.
Use $C\ge B_k$, $B_1\ge0$ and $\sum_{j=2}^k 1/j\ge\log k-1$.
\end{proof}

\subsection{Fluctuations below the benchmark}
\begin{lem}\label{variance}
For any starting law,
\[
                 \E\big[(w(s)-C)_+^2\big]\le36\,w(s)d.
\]
\end{lem}
\begin{proof}
We give the variance argument to specify the constants. Fix the
starting state. A singleton is immediate, so $d\ge1$.
Write $\mu=\E C$ and let $f_D(x)$ denote the mean time from $x$
to visit every member of $D$, with $f_\varnothing=0$. Its oscillation
in $x$ is at most $d$ by hitting a different start first. Removing
one target decreases $f_D$ by at most $d$ pointwise, by hitting the
omitted target after the others.

Let $D_j$ be the unvisited set through step $j$ and set
\[
  Y_j=f_{D_j}(X_j),\qquad U_j=\max_x f_{D_j}(x),\qquad
  Z_j=U_j-Y_j,\qquad M_j=(j\wedge C)+Y_j .
\]
The process $M_j$ is the martingale of conditional expectations of
$C$ (the first term is $\min(j,C)$). We have $0\le Z_j\le d$,
$U_0\le\mu+d$, and $U$ decreases to zero in drops of at most $d$.
Use $\Delta$ for a one-step forward difference. Squaring $Z$ and
telescoping, with $\Delta Z=\Delta U+\1_{\{j<C\}}-\Delta M$, gives
\[
 \E\sum_j(\Delta Z_j)^2
 \le-2\E\sum_j Z_j\Delta U_j\le2d U_0 .
\]
The martingale term has mean zero and the time term has favorable
sign. The identities follow first at bounded horizons and then by
passage to the limit. The terminal square vanishes, and all moments
of $C$ are finite by a geometric tail on a finite irreducible chain.
Consequently
\[
 \Var(C)=\E\sum_j(\Delta M_j)^2
 \le 2\mu+2d U_0+4d U_0\le8d(\mu+d).
\]
We used $(1+\Delta U)^2\le1+(\Delta U)^2$ before cover and
$\sum(\Delta U)^2\le d U_0$.

Write $w=w(s)$. If $d\ge w$ the claim is immediate. Otherwise, when
$\mu\ge w$ use $(w-C)_+\le(w/\mu)(\mu-C)_+$ to get a bound $16dw$
on the second moment. When $\mu<w$, Lemma~\ref{mean} gives
$w-\mu\le d/2$, and the second moment is bounded by
$2(w-\mu)^2+2\Var(C)\le36dw$. Mixing over the starting state proves
the lemma.
\end{proof}

\section{Partitioning a walk that might cover early}
Return to the original chain and fix an integer $0\le t\le nL$.
Assume $p=\PP_\lambda(C\le t)>0$. Define
\begin{equation}\label{occup}
  \ell_i=\frac{1}{\pi_i}\E_\lambda\sum_{k=0}^t\1_{\{X_k=i\}},
  \qquad
  \sum_i\pi_i\ell_i=t+1,\qquad
  \frac p{\pi_i}\le\ell_i\le\frac{t+1}{\pi_i}.
\end{equation}

\subsection{Two uses of the same expected counts}
Let $T_i^+=\min\{k\ge1:X_k=i\}$. For $i\ne j$ put
$q_{ij}=\PP_i(T_j<T_i^+)$. One has
\begin{equation}\label{renew}
                 r_{ij}=\frac1{\pi_i q_{ij}}.
\end{equation}
Indeed, starting from $i$, the length of the trip to $j$ and back
to $i$ has mean $r_{ij}$. The first return cycle has mean $1/\pi_i$
by the return-time formula. If the cycle misses $j$, the whole trip
is still required, giving \eqref{renew} by first-step renewal.

For a nonempty $B\subseteq V$, the trace on $B$ lists the walk at
its successive visits to $B$ starting with the first entrance,
counting consecutive visits separately. This is an irreducible
Markov chain, reversible with stationary law $\pi(\cdot\mid B)$
by reversing the finite paths between consecutive visits. For
$i,j\in B$, the event in $q_{ij}$ is unchanged by taking the trace.
By \eqref{renew} its commute metric is therefore
\begin{equation}\label{trace}
                        r^B_{ij}=\pi(B) r_{ij}.
\end{equation}
Equation \eqref{trace} counts trace steps and omits the time spent
outside the trace.

\begin{lem}\label{occ}
For distinct states $i,j$ and every nonempty $B$, let
$u_B=\pi(B)\max_{i\in B}\ell_i$. The original commute time, the
trace diameter $d_B$ and the largest expected trace cover $m_B$
satisfy
\[
           p\,r_{ij}\le\ell_i+\ell_j,\qquad
           d_B\le 2u_B/p,\qquad m_B\le3u_B/p^2 .
\]
\end{lem}
\begin{proof}
Consider the count of times $0\le k\le t$ at which $X_k=i$ and the subsequent path
hits $j$ before returning to $i$. Its expectation is
$\pi_i\ell_i q_{ij}=\ell_i/r_{ij}$. Allowing the subsequent path
to run beyond $t$ only increases the count available for this bound.
If the walk covers by $t$, one of the two oriented counts is positive,
by considering the last departure from the earlier state before the
first visit to the later one. This proves the first inequality.
Equation \eqref{trace} proves the second.

Let $N_B$ be the number of visits to $B$ through $t$ and let $C^B$
be the cover time in trace steps of the actual infinite walk, with
its entrance distribution. Its expected value is at least $m_B-d_B$,
since the oscillation over starts is at most $d_B$. On $\{C\le t\}$
the trace cover is complete by the visits already counted.
Otherwise, from the first visit to $B$ strictly after $t$ a fresh
trace cover costs at most $m_B$ in conditional expectation, allowing
all previously seen vertices to be forgotten. This visit has trace
index $N_B$, whether or not $B$ was entered before the deadline.
Condition at time $t$ and use the strong Markov property at the
subsequent entrance to obtain
\[
        m_B-d_B\le\E_\lambda C^B
                  \le\E_\lambda N_B+(1-p)m_B\le u_B+(1-p)m_B .
\]
The assertions follow. No conditioning of the trace transition
probabilities on a successful cover is involved.
\end{proof}

\subsection{A partition with small total trace diameter}
Group the states into nonempty bins $B$ according to dyadic intervals
of $\ell_i$, with left endpoints $p\,2^j$ for $j\ge0$. If $H$ is
the number of bins then
\begin{equation}\label{bins}
 \sum_B u_B\le2(t+1),\qquad
 H\le 1+\log_2\frac{t+1}{p\pi_{\min}} .
\end{equation}
For a stationary start $\ell_i=t+1$ for every $i$, and $H=1$
regardless of $\pi_{\min}$.

\begin{lem}\label{pack}
For each $\eta>0$ the state space admits a partition into $N$ cells
$A$ whose trace diameters obey
\begin{equation}\label{budget}
   \log N\le\log H+1+\frac{16}{p^2\eta},\qquad
   \sum_A d_A\le4\eta(t+1).
\end{equation}
\end{lem}
\begin{proof}
Within each $B$ use its trace metric. Choose a maximal set of points
at pairwise distances greater than $\rho=\eta u_B$. This is a covering
net of radius $\rho$. For a packing bound, group the selected points
by the potential $b_i$ of the trace on $B$ in intervals of length
$\rho/2$. This uses at most $1+2d_B/\rho\le1+4/(p\eta)$ groups.
In each group, every directed hitting mean between distinct points
exceeds $\rho/4$ by \eqref{basic}. Applying the permutation argument
of Lemma~\ref{mean} to $k$ points of such a group gives
$m_B\ge(\rho/4)(\log k-1)$. Thus
$k\le\exp(1+12/(p^2\eta))$. Taking logarithms after summing over
the bins gives the first bound of \eqref{budget}, since
$\log(1+4/(p\eta))\le4/(p^2\eta)$.

Assign each point of $B$ to a nearest selected point, breaking ties
deterministically. Each resulting cell $A$ has diameter at most
$2\rho$ in the metric of $B$. Taking a trace again changes that
diameter by a factor $\pi(A)/\pi(B)$, by \eqref{trace}. Summing
over the cells within $B$ gives at most $2\eta u_B$. Sum over $B$
and apply \eqref{bins}.
\end{proof}

\section{Proof of Theorem~\ref{main}}
For each cell $A$ of Lemma~\ref{pack} put $s_A=|A|$, $w_A=w(s_A)$
and consider the cover $C^A$ of its actual trace. These variables
can be dependent. On every path
\[
                 \sum_A C^A\le C+1-N\le C,
\]
because at least $1+C^A$ of the first $C+1$ visits belong to $A$.
By \eqref{w} and convexity of $x\log x$,
\begin{equation}\label{total}
 W:=\sum_A w_A\ge n\big[L-\log N-3-\log(1+L)-\log(1+2L)\big],
 \qquad W\le nL .
\end{equation}
Use Lemma~\ref{variance} for each trace from its actual entrance law.
The triangle inequality in $L^2$, followed by Cauchy--Schwarz and
\eqref{budget}, gives
\begin{align}
  \sqrt p\,(W-t)_+
  &\le\|(W-C)_+\|_2
    \le\sum_A\|(w_A-C^A)_+\|_2
    \le 6\sum_A\sqrt{w_A d_A}\notag\\
  &\le 6\sqrt{4\eta(t+1)nL}\le17nL\sqrt\eta .\label{sum}
\end{align}
Choose $\eta=1/(pL^{2/3})$. By \eqref{budget} and
\eqref{total}--\eqref{sum},
\begin{equation}\label{quantile}
  L-\frac tn\le \log H+4+\log(1+L)+\log(1+2L)
                         +\frac{33 L^{2/3}}{p}.
\end{equation}
This inequality retains the actual number of occupation bins.

For each claimed probability bound choose $t$ as the floor of its
deadline. Negative deadlines and $p=0$ are immediate. For
$p<L^{-1/3}$ the result already holds. Otherwise, when
$\pi_{\min}\ge n^{-2}$, \eqref{bins} gives $H\le10L$ since
$t+1\le 2nL$ and $L\ge1$. This applies to every connected simple
graph by the degree formula for $\pi$. At stationarity $H=1$.
For general starts and chains,
$H\le10L(1+\log(1/\pi_{\min}))$ by the same calculation.
Finally
\[
 \log(10L)+4+\log(1+L)+\log(1+2L)
       \le 4+\log60+3\log L\le 12L^{2/3}\quad (L\ge1).
\]
In each case \eqref{quantile} gives $\epsilon L\le45L^{2/3}/p$,
as required. \hfill$\square$

\subsection{Concentration for asymptotically fastest chains}
\begin{cor}\label{fast}
Suppose $\E_\pi C\sim n\log n$ along any sequence of finite irreducible
reversible chains. Then
\[
  \max_{i,j}\E_i T_j=o(n\log n),\qquad
  \sup_i\E_i\left|\frac{C}{n\log n}-1\right|^a\longrightarrow0
         \quad\text{for every fixed }a>0.
\]
\end{cor}
\begin{proof}
Theorem~\ref{main} gives $\E_\pi(1-C/(nL))_+\to0$ by boundedness.
The mean assumption gives the same conclusion for the positive
excess, hence $L^1$ convergence at stationarity. To exclude a slow
target, run the chain on an independent rate-one Poisson clock.
The continuous time to cover, conditional on the discrete path, is
a sum of $C$ independent unit exponentials. Its difference from $C$
divided by $nL$ tends to zero in $L^2$ since the mean square of the
difference before rescaling is $\E_\pi C$.

For target $i$, write $\tau_i$ for its hitting time on this clock.
For $u\ge0$ the stationary survival probability is a nonnegative
mixture of exponentials
\[
      \PP_\pi(\tau_i>u)=\sum_j a_j e^{-\lambda_j u},\qquad
      a_j\ge0,\quad\sum_j a_j\le1,\quad \lambda_j>0 .
\]
Indeed this is the quadratic form on the constant function of the
killed semigroup outside $i$, self-adjoint in stationary measure.
By the spectral theorem the weights are squared projection norms.
Hence for every $\delta>0$,
\[
 \E_\pi\tau_i=\sum_j\frac{a_j}{\lambda_j}
 \le \delta nL+e^{2/\delta}\E_\pi(\tau_i-2nL)_+ .
\]
Split the sum at $1/\lambda_j=\delta nL$. The excess is bounded by
that of the continuous cover, which is $o(nL)$ uniformly in $i$.
Let $\delta\downarrow0$ after taking limits. Thus
$\max_i b_i=o(nL)$ in step units too. For any start $x$, hitting a
fresh independent stationary point before proceeding to $i$ gives
$h_{xi}\le K+b_i$, where the random-target mean
$K=\sum_j\pi_j h_{xj}=\sum_j\pi_j b_j$ is independent of $x$.
This last identity follows by summing $Qh_{\cdot j}=\pi-e_j$
against $\pi_j$. The claimed maximal hitting bound follows.

Hitting another starting state before starting a fresh cover shows
that all cover means differ by $o(nL)$. The variance estimate in the
proof of Lemma~\ref{variance} therefore gives concentration uniformly
over starting states. The maximum over starts of the survival
probability of $C$ is submultiplicative at integer times by the Markov
property. Markov's inequality at $\lceil 3nL\rceil$ thus gives a
uniform exponential tail on this scale for large $n$. This proves
convergence of all the indicated moments.
\end{proof}

\section{Scope and verification}
The main bound is uniform over graphs. It gives no useful small-order
numerics with the displayed constant. Its proof uses only the local
mean and variance estimates, the exact trace identity, and
\eqref{occup}--\eqref{sum}. It needs no assumption of uniform
stationary mass, a spectral gap or a transitivity condition in the
stationary version.

The accompanying program checks the identities on finite examples
by exact arithmetic. It computes the probability of coverage by the
deadline on the full visited-set space. Separately it forms every
nonempty trace by eliminating its complement, solves for the trace
hitting means and the first two cover moments, and checks the
inequalities of Lemma~\ref{occ} using the original occupation counts.
The $66$ chains include all connected simple graphs on three and
four labeled vertices, weighted examples, and paths with strong drift.
There are $1{,}294$ nonempty traces, $6{,}630$ pair bounds and
$20{,}019$ trace cover bounds in the check. These are tests of the proof ingredients; all asymptotic statements rest unconditionally on the proofs above.

\subsection*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\subsection*{Where the proof uses the assumptions}
The mean estimate uses reversibility twice, in the symmetric commute
bound and in the telescoping potential. The passage to a trace preserves
reversibility. The partition counts rely on the deterministic deadline
and take expectations under the original path law. They do not assume
that the process remains Markov under conditioning on early coverage.
For simple graphs the degree formula is needed only at the very end.
For a stationary start there is just one occupation bin, so even this
use of a mass bound disappears.

\end{document}